\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Five unknowns after inverting a prime},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\newcommand{\resultlocalfive}{For every fixed odd prime
\(p\) and every computably enumerable set
\(D\subseteq\mathbb N\), one can effectively construct
\(P_p\in\Z[e,h,E,v,X,t]\) such that for \(e\in\mathbb N\)
\[
 e\in D\quad\Longleftrightarrow\quad
 P_p(e,\cdot)=0\ \text{has a solution in }\Z^5
 \quad\Longleftrightarrow\quad
 P_p(e,\cdot)=0\ \text{has a solution in }R_p^5 .
\]
In particular the five-variable decision problem over \(R_p\)
is undecidable.}
\newcommand{\resultoddstrong}{For every odd prime \(p\)
and every computably enumerable set \(D\subseteq\mathbb N\),
one can effectively construct \(P_p^*\in\Z[e,h,E,v,X,t]\)
such that, at each \(e\in\mathbb N\), its zero sets in
\(R_p^5\) and \(\Z^5\) coincide and are nonempty exactly
when \(e\in D\).}
\newcommand{\resultdyadicfive}{For every computably enumerable
set \(D\subseteq\mathbb N\) one can effectively construct
\(P_2\in\Z[e,h,E,v,X,t]\) such that for \(e\in\mathbb N\)
\[
 e\in D\quad\Longleftrightarrow\quad
 P_2(e,\cdot)=0\ \text{has a solution in }\Z^5
 \quad\Longleftrightarrow\quad
 P_2(e,\cdot)=0\ \text{has a solution in }R_2^5 .
\]
Every zero in \(R_2^5\) at a nonnegative integer input
already lies in \(\Z^5\).
In particular the five-variable decision problem over
the dyadic rationals is undecidable.}
\title{\bfseries Five unknowns for Hilbert's tenth problem\\after inverting a single prime}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For each fixed prime \(p\) we construct a polynomial in
five unknowns over \(\Z[1/p]\) representing any given
computably enumerable subset of the nonnegative integers.
At each input every zero already has integral coordinates.
Starting from the mixed Pell representation of Sun and
Xie, we introduce two moduli to detect a sign and the
denominators of three coordinates.
A cyclotomic congruence controls the last denominator,
and estimates for primes in shifted quadratic forms supply
compatible residues. For \(p=2\) we recover a power of two
in the index by reading the Pell point at an odd prime.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

An equation without an integral solution can acquire one
when a prime is inverted. For example, \(pX=1\) has
this property. We ask whether the five unknowns in an
undecidability construction over the integers can be kept
when all five may have arbitrarily large powers of \(p\)
in their denominators.

Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} established the Diophantine
representation of computably enumerable sets.
Poonen~\cite{Poonen03} obtained undecidability even for
certain subrings of \(\Q\) in which a density-one set
of primes is inverted. Here the number of unknowns is
the issue. Sun and Xie~\cite[Proposition 9.3]{SX} give
five unrestricted integer unknowns and a separate result
with three integer unknowns and one nonnegative unknown.
We use the intermediate congruences in their preprint,
including their effective construction and both directions
of their decoding argument. This dependence is substantive.

Write \(\mathbb N=\{0,1,\ldots\}\) and \(R_p=\Z[1/p]\).
The polynomial may depend on \(p\). The following two
statements cover all primes.
\begin{restated}{th:odd56}
\resultoddstrong
\end{restated}
\begin{restated}{th:sx56}
\resultdyadicfive
\end{restated}

The linked moduli in Section~\ref{sec:gate55} separate two
uses of quadratic reciprocity. One forces the sign of the
window expression and detects poles of the slow parameter
and the residual. The other detects poles of the coefficient
that chooses the first modulus. The prime theorem of Fuchs,
Hsu, Rickards, Schindler and Stange~\cite{FHRSS55} permits
a primitive representation while avoiding the prime factors
of an already chosen period. Section~\ref{sec:five55}
then places the new residue tests on the existing fast
Pell ordinate. No primality condition occurs in the final
equation. In the strengthened odd-prime construction
we use the estimate in \cite[Lemma 3.6]{FHRSS55} for
one specified admissible class. In the dyadic construction
we use a primitive sixteenth root to make both moduli odd,
so that they retain all their information after inverting
two.

\section{Two linked moduli}\label{sec:gate55}

Write \(R_p=\Z[1/p]\), where \(p\) is any odd prime. Congruences in this section are in \(R_p\) unless
specified otherwise. A prime of an element means a rational
prime other than \(p\) at which its valuation is positive.
We will detect a sign and three integrality conditions using
only one new parameter. A later Pell equation supplies the
residue variable.

\subsection{Several quadratic characters at one modulus}
For an odd nonzero \(N\in R_p\) and \(a_1,\ldots,a_r\in R_p\)
that are units at every prime of \(N\), define
\[
 \mathcal C_N(X)=
 \prod_{\epsilon\in\{-1,1\}^r}
 \left(X-\sum_{i=1}^r\epsilon_i N^{i-1}\sqrt{a_i}\right).
\]
The polynomial belongs to \(\Z[N,a_1,\ldots,a_r,X]\) in
formal parameters, since the product is invariant under
independent sign changes in the formal square roots.

\begin{lemma}\label{lem:packed55}
Let \(b>2^r(r-1)\). If \(N^b\mid\mathcal C_N(X)\) for
\(X\in R_p\), every \(a_i\) is a square modulo every prime of
\(N\). Conversely, if these residue conditions hold, the test
has a solution in \(\Z\). If \(N\) is an integer prime to \(p\)
one can impose the test on a residue class modulo \(N^b\).
\end{lemma}
\begin{proof}
At \(q\mid N\) all the indicated roots lie in the unramified
quadratic extension of \(\Q_q\), by lifting over \(\F_{q^2}\).
Let \(i\) be the first index with nonsquare residue, if any.
For any signed sum its difference from its Frobenius conjugate
has valuation \((i-1)v_q(N)\). Indeed the first changed term
has this valuation, since \(q\) is odd, and later terms have
strictly larger valuation. Since \(X\) is fixed by Frobenius,
no factor can have larger valuation. The product cannot pass
the test. Conversely choose local square roots by Hensel's
lemma, take the sum with all plus signs to precision
\(q^{bv_q(N)}\), and combine these residues by the Chinese
remainder theorem.
\end{proof}

\subsection{An integrality test at the inverted prime}
Choose distinct primes \(s,d,r>7\) different from \(p\)
with
\[
 \begin{gathered}
s\equiv d\equiv1\bmod4,\quad
 (p/d)=-1,\quad (p/s)=-(-1/p),\\
 r\equiv p\bmod4,\quad pr\equiv1\bmod s,\quad r>s+1 .
\end{gathered}
\]
Here the symbols in parentheses are Legendre or Jacobi
symbols. These choices are effective by reciprocity, the
Chinese remainder theorem and Dirichlet's theorem. On integers
prime to \(4s\) put
\(\chi(a)=(-1)^{(a-1)/2}(a/s)\), extended multiplicatively
to fractions of such integers. Then
\[
 \chi(-1)=\chi(p)=\chi(r)=-1,\qquad
 \chi(a)=(-s/a)\quad(a>0).
\]
Let \(W\) be a nonzero odd integer prime to \(prs\),
divisible by \(d\) and by every odd prime factor of
\((pr-1)(pr-s-1)\) other than \(p,r,s\).
For \(h,E,v,\alpha\in R_p\) put
\begin{equation}\label{eq:linked55}
\begin{aligned}
 G&=h^2+pE^2,\qquad
 \Theta=1+4p(srW)^2\alpha,\qquad
 \Psi=1+4p(srW)^2G^2,\\
 N&=(s+1)\Theta\Psi-s+4rW\Theta\Psi v,\qquad
 M=1+(N-1)/(pr).
\end{aligned}
\end{equation}
In particular \(N\equiv1\bmod4rW\) and
\(M\in R_p\) is one modulo \(4W\). Both are nonzero.
The only possible common prime is \(s\), since any such
prime divides \(pr-1\) and no prime of \(W\) divides \(N\).
Use the ordered list \((-s,-1,d,p,\Theta,\Psi)\)
in \(\mathcal C_N\). For \(b\ge321\) impose
\begin{equation}\label{eq:tests55}
       N^b\mid\mathcal C_N(X),\qquad M\mid X^2+s .
\end{equation}

\begin{proposition}\label{prop:reverse55}
Suppose \(\alpha\) is integral whenever \(h,E\) are integral.
If \eqref{eq:tests55} holds in \(R_p\), then
\(h,E,v\in\Z\), \(\alpha\ge0\), and \(N,M\) are positive
integers with \(p\nmid N\) and \(v_p(M)\) even.
\end{proposition}
\begin{proof}
If \(s\mid N\), the first radical has valuation \(1/2\)
at \(s\), and each later term has valuation at least one.
Since \(X\) is integral at \(s\), each factor has valuation
at most \(1/2\), so the product has valuation at most \(32\).
This contradicts the first test. Thus \(s\nmid N\) and
\(s\nmid M\), since \(M\equiv N\bmod s\). Now all six
entries are units at primes of \(N\), using
\(N\equiv-s\bmod\Theta\Psi\).

Write \(N=\epsilon p^k N_0\) with \(\epsilon=\pm1\),
\(k\in\Z\) and \(N_0\) a positive integer prime to \(p\).
By Lemma~\ref{lem:packed55} all primes of \(N_0\) are
one modulo four. Also the Jacobi symbol \((d/N_0)\) is one,
so \((N_0/d)=1\). Here and below a symbol with bottom
argument one is one. Since \(N\equiv1\bmod d\) and
\((-1/d)=1\), we get \((-1)^k=1\). Now the congruence
modulo four gives \(\epsilon=1\).

For each of \(F=\Theta,\Psi\), write
\(F=\sigma p^j F_0\) with the same conventions. The tests
for \(F,p,-1\) give \((F_0/N_0)=1\). Reciprocity gives
\((N_0/F_0)=1\) since \(N_0\equiv1\bmod4\). But
\(p^k N_0\equiv-s\bmod F_0\) and \(k\) is even.
Consequently \(\chi(F_0)=(-s/F_0)=1\).
Since \(F\equiv1\bmod4s\), we have
\(1=\chi(F)=\sigma(-1)^j\).
Since \(\Psi>0\), its valuation is even. If \(h\) or \(E\)
had a pole at \(p\), the valuations of the two nonzero terms
of \(G\), when both occur, would have opposite parity.
Thus \(v_p(G)<0\), and \(v_p(\Psi)=1+2v_p(G)<0\)
would be odd. Hence \(h,E\) and then \(\alpha\) are integral.
Now \(\Theta\equiv1\bmod p\) in \(\Z\), so \(\Theta>0\),
which implies \(\alpha\ge0\).

The test for \(-s\) gives \(\chi(N_0)=1\), so
\(\chi(N)=1\). We have \(M>0\) and \(\chi(M)=1\),
since \(M\equiv N\bmod s\) and both are one modulo four.
Each prime of \(M\) has character one by the second test.
Hence \(v_p(M)\) is even. If \(k\ne0\), then
\(v_p(M)=\min(k,0)-1\) is odd.
Hence \(k=0\), and \(v_p(M)\ge-1\) gives
\(v_p(M)\ge0\). Finally \(4rW\Theta\Psi\) is a unit at
\(p\), so \eqref{eq:linked55} gives \(v\in\Z\).
\end{proof}

\begin{proposition}\label{prop:forward55}
Let \(h,E,\alpha\in\Z\), \(\alpha\ge0\), and let \(P\)
be any positive integer. Infinitely many integers \(v\)
give a prime \(N\) and a positive integer \(M\) with
\(\gcd(NM,pP)=1\) for which \eqref{eq:tests55} holds
over \(\Z\) on some residue class of \(X\) modulo \(N^b M\).
\end{proposition}
\begin{proof}
Prescribe \(N\equiv1\bmod |W|\) and
\(N\equiv-s\bmod\Theta\Psi\). These odd moduli are
coprime to one another and to \(prs\).
Both \(N\) and \(N+pr-1\) are units modulo each.
For the second modulus this uses
\(\gcd(pr-s-1,\Theta\Psi)=1\), by the choice of \(W\)
and the factors \(prs\) in the formula for \(\Theta,\Psi\).
At each remaining odd prime of \(P\) outside \(prs\)
avoid \(0,1-pr\), which removes at most two classes.
Combine the requirements into \(\ell\bmod m\).

Apply the theorem of Fuchs, Hsu, Rickards, Schindler and
Stange~\cite[Theorem 1.1]{FHRSS55} to \(x^2+4sy^2\), with
multiplier \(pr\) and shift \(1-pr\). The discriminant is
\(-16s\), the leading coefficient is one, the shift is even
and prime to the multiplier, and
\(\gcd(m,32spr)=\gcd(m,\ell(\ell+pr-1))=1\).
Thus infinitely many odd primes \(N\equiv\ell\bmod m\)
different from \(s\) satisfy
\[
 N=pr(x^2+4sy^2)+1-pr,\qquad \gcd(x,y)=1 .
\]
The odd integer \(M=x^2+4sy^2\) is one modulo four and
prime to \(s\), since \(M\equiv N\bmod s\).
Every prime divisor of \(M\) has character one,
by primitivity. This excludes \(p,r\).
It follows that \(N\equiv1\bmod4pr\),
\(\gcd(NM,pP)=1\), and \(\gcd(N,M)=1\).
In particular \(N\equiv1\bmod4rW\). Thus
\[
 v=\frac{N+s-(s+1)\Theta\Psi}{4rW\Theta\Psi}
\]
is an integer, using also \(\Theta\Psi\equiv1\bmod4rW\).
The entries \(-1,d,p\) are squares modulo \(N\) by
reciprocity. Since \(\chi(M)=1\) and \(N\equiv M\bmod4s\),
we have \((-s/N)=1\). For \(F=\Theta,\Psi\), we have
\(F>0\), \(F\equiv1\bmod4s\), and
\((F/N)=(N/F)=(-s/F)=1\).
Apply Lemma~\ref{lem:packed55} and lift a square root of
\(-s\) modulo \(M\). The two classes combine since the
moduli are coprime.
\end{proof}

\begin{example}\label{ex:pfive55}
Take \(p=5,s=17,d=13,r=41,W=429\).
Here \(pr-1=204\) and \(pr-s-1=187\), so the necessary
odd primes outside \(prs\) are \(3,11\).
With \(h=E=\alpha=0\) and \(v=350\) the two primes are
\[
    N=24624601,\qquad M=120121=13^2+68\cdot42^2 .
\]
In particular \(101531^2\equiv-17\bmod M\).
The resulting class of \(X\) modulo \(N^bM\) can still
be intersected with any class modulo \(2^8\cdot3^2\).
The coefficient \(s=17\) is useful here because
\(-1\) is a square at five while \(-17\) is not.
\end{example}

\section{Five variables over a rational localisation}\label{sec:five55}

\begin{theorem}\label{th:five55}\resultlocalfive\end{theorem}

We use the mixed construction in Sun and Xie~\cite[Section 9]{SX}
as an input. The proof below also identifies where the
construction is used. Throughout, \(T_j(t),D_j(t)\) are the
coefficients of \(1,\sqrt{t^2-1}\) in
\((t+\sqrt{t^2-1})^j\), with signed integer index \(j\).
These are integral polynomials, with \(D_j(1)=j\) and
\(T_j(1)=1\).

\subsection{The index of a Pell point over \(R_p\)}

\begin{lemma}\label{lem:localpell55}
If \(T>1\) is an integer and \(v_p(T^2-1)\) is odd, every
\(J_f,X\in R_p\) satisfying
\[
             J_f^2=1+(T^2-1)X^2
\]
has \(J_f=\pm T_n(T)\), \(X=D_n(T)\) for some \(n\in\Z\).
\end{lemma}
\begin{proof}
Write \(T^2-1=p^{2a}D_1^*\), where \(v_p(D_1^*)=1\).
A pole of \(p^aX\) would give a negative odd valuation
on the right, so \(p^aX,J_f\) are integers. In
\(\Z[\sqrt{D_1^*}]\) let \(t+s\sqrt{D_1^*}>1\) be the
least norm-one unit greater than one. It exists since
\(T+p^a\sqrt{D_1^*}\) is such a unit, and bounded positive
units above one have bounded integral coefficients by
conjugation. Division by powers of the least unit shows
that it generates the positive norm-one group.

Write \(T+p^a\sqrt{D_1^*}=(t+s\sqrt{D_1^*})^m\),
\(m\ge1\). Then \(p^a=sD_m(t)\), and \(m\) is odd by
the doubling identity. If \(m=2r+1\ge3\), then
\[
 D_m(t)=(D_{r+1}(t)-D_r(t))(D_{r+1}(t)+D_r(t)).
\]
Both factors are odd, since \(D_j(t)\equiv j\bmod2\),
and coprime since consecutive ordinates are coprime.
They exceed one by the recurrence
\(D_{j+1}=2tD_j-D_{j-1}\), with \(t\ge2\) and
\(D_0=0,D_1=1\). This contradicts \(sD_m(t)=p^a\).
Thus \(m=1\). Taking powers and allowing a common minus
sign proves the assertion, since negating the index
reverses the ordinate.
\end{proof}

\subsection{The precise input from the mixed construction}
Use the Davis--Putnam--Robinson and Matiyasevich
theorem~\cite{DPR,Mat} to choose a polynomial with parameter
\(e\) representing \(D\) by nonnegative integer witnesses.
One may ensure nonconstant dependence on these witnesses by
adding a fresh square to the square of the equation.
We recall the data used from the finitely many choices
of coefficients in~\cite[Proposition 9.3, pp.~58--63]{SX}.
Each such choice is called a chart. All constant exponents
are fixed before the input \(e\) is given.

Let \(\ell_0=3\) if \(p\ne3\) and \(\ell_0=7\) otherwise.
Choose \(A\) divisible by \(sr\ell_0\). If \(p\equiv3\bmod4\)
choose \(A\equiv0\bmod p\). Otherwise choose an element
\(\xi\) of order \((p+1)/2\) in the norm-one subgroup
of \(\F_{p^2}^{\times}\) and require
\(A\equiv(\xi+\xi^{-1})/2\bmod p\).
That order is odd and greater than one, so \(\xi\notin\F_p\).
In both cases \(\Delta=A^2-1\) is a nonsquare unit at \(p\).
In the second case the two roots of
\(x^2-2Ax+1\) are \(\xi,\xi^{-1}\) modulo \(p\).

Here are details of compatibility with~\cite[Proposition
9.1 and Lemmas 9.3--9.4]{SX}. In the slow step \(C\)
include \(p+1\) as a factor, with its prime divisors among
the fixed primes in \(V_0\) from the outset. Impose the
chosen residues on \(A_{\rm seed}\), still \(9\bmod18\)
and \(1\bmod Q\), where \(Q\) is the prescribed power
of two. Such seeds are arbitrarily large. In their notation
\[
 A=A_{\rm seed}\,c(e)^2\prod_{i=1}^4(1+iB_0c(e))^2
                   (1+18K_{\rm base}(e+1)^2),\qquad
 c(e)=1+M_{\rm base}(e+1).
\]
Include \(p\) in the fixed multiples for \(B_0,M_{\rm base}\)
and \(K_{\rm base}\) at their respective choice steps.
Then \(A\equiv A_{\rm seed}\bmod p\). The coprimality
of the four centre factors is unchanged. Indeed a common
prime of two factors would divide \(B_0(i-j)\), hence
\(B_0\) since \(6\mid B_0\). The factors and \(c(e)\)
are still units at every prime dividing \(V_0(0)\ne0\).
The lower bounds on \(A\) for nonvanishing of the
clearings are preserved.

For a slow parameter \(h\), a first monic root \(Y\), and
an independent residual \(E\), put
\[
 \Delta=A^2-1,\quad \omega=\sqrt\Delta,\quad
 \lambda=A+\omega,\quad u=V(e)h,\quad
 Y^2=1+\Delta u^2,\quad Z=Y+\omega u .
\]
The positive integer polynomial \(V\) is the slow multiplier
of~\cite[Lemma 9.4]{SX}. Write
\(R+\omega H=\lambda Z^C\), where \(4\mid C\).
The parent units have the form \(\lambda Z^{C2^i}\).
The raw moduli come from ordinates of odd index and
half-traces of even index, with the prescribed powers
including \(H^4\). Here the indices refer to powers of
\(\lambda\) on integral trajectories.
Write \(B\) for the main product, \(Z_0=\sum_i V_iB_i\)
for the weighted sum of complementary products, and
\(H_\star\) for the polynomial cutoff. With the fixed
weight exponents \(\kappa\ge J\) use
\[
         \alpha=(H-H_\star(e))B^2-16E^2H^{2(\kappa-J)} .
\]
This is exactly~\cite[(9.16)]{SX} on substituting
\(E=XZ_0-B\ell\). We keep \(E\) as a variable and impose
\(B\mid XZ_0-E\). Thus \(\ell\) is recovered by division.
The original \(X=2x+1\) is recovered from our unrestricted
\(X\) by the test \(Q\mid X-\gamma\), where
\(\gamma=1+Q/2\) and \(Q\ge8\).

For clarity, the following properties of the integer
construction are used.
\begin{enumerate}
\item The programmed half-trace \(T_0=T_0(e,h,Y,E)\)
is a polynomial with denominators depending only on \(e\),
integral for integral slow data and residual. It is greater
than one and congruent to one modulo \(3\) and \(Q\).
The remaining variable tests are congruences in the fast
pair \(X,J_f\), with coefficients integral on these slow
data. They use the raw nonmixed moduli and mixed moduli
\(K'=K/\rho_K(A)\) obtained by removing the whole seed.
The test modulo \(K'\) uses the difference between \(J_f\)
and its prescribed half-trace. See~\cite[Lemmas 9.4,
9.5, 9.9]{SX}. Use their full powers for every port.
Include the test modulo \(B\) just described. The original
orientation test is \(3\mid J_f-1\).
\item On integral data with \(\alpha\ge0\), if the tests
hold with \(X=D_n(T_0)\) and \(J_f=T_n(T_0)\), then
the source has a solution. Here \(n\) may be signed.
The test modulo \(Q\) excludes zero.
\item Conversely a source solution supplies a chart, fixed
integral slow data and residual with \(\alpha>0\), and a
class \(n_0\bmod P\) of fast indices, \(P>0\), on which
the tests hold for the same two polynomial sequences.
This is the common class in~\cite[Corollary 9.1 and
pp.~61--63]{SX}. We may include the periods modulo the
full moduli by taking a subclass containing one successful
index. Such periods exist by the invertible Pell recurrence.
\end{enumerate}
These are inputs from the preprint. Only the two polynomials
\(D_n,T_n\) and the indicated moduli are used to transport
tests to a new base. No assumption on the distribution of
successful indices is needed beyond the stated class.

\subsection{Local properties before testing the sign}
Suppose \(h,E\in R_p\) and the first root is rational.
Then \(u,Y\in\Z\). Indeed a pole of \(u\) at \(p\)
would give \((Y/u)^2\equiv\Delta\bmod p\),
and the slow equation gives integrality at all other
primes. The unit \(Z\) is \(\pm\lambda^j\) for a signed
integer \(j\), since \(\lambda\) is the least norm-one
unit above one in \(\Z[\omega]\) by its ordinate one.
Consequently all the parent indices are odd.
At a prime dividing \(A\) we have \(\lambda^2=-1\)
in the quadratic coefficient algebra modulo that prime.
Thus every odd-index ordinate and every even-index
half-trace is \(\pm1\) there. At \(p\equiv1\bmod4\)
each parent reduces to \(\lambda\), since \(p+1\mid C\).
Its ordinate is one. No power of this element of odd
order can have zero half-trace, since its square would
then be \(-1\). The ordinate moduli used here come from
the parents themselves, including \(H\). Other measured
ordinates in the tests occur in numerators only.
By the recurrence at the odd base \(A\), every raw
modulus is odd. In particular the entire raw product
is prime to \(2prs\ell_0\).

We record explicitly why the trace and the test numerators
are integral away from \(p\) even before \(h,E\) are known
to be integers. The identities \(u=Vh\), \(Y^2=1+\Delta u^2\)
give \(Z^C\equiv1\bmod V\) in the coefficient algebra over
\(R_p\), so \(H\equiv1\), \(R\equiv A\bmod V\).
For a mixed raw support \(K\) the seed \(\rho_K\) and
clearing \(\delta_K\) of~\cite[Lemma 9.5]{SX} satisfy
\(\rho_K^2\delta_K\mid V\). Thus
\[
 K\equiv\rho_K\bmod\rho_K^2\delta_K,\qquad
 K'=K/\rho_K\in R_p,\qquad
 I_K=(1-K')/\delta_K\in R_p .
\]
These divisions are precisely the whole-seed inverses
used in the programming formula. The products with the
integral Bezout coefficients, the cleared weights, and
the ordinates and half-traces of fixed unit powers use
ring operations. Hence \(T_0\in R_p\), and the old
numerators belong to \(R_p\) whenever \(X,J_f\) do.
In particular no variable prime of a polynomial clearing
of \(T_0\) has to be excluded in choosing a new modulus.
This argument does not require \(V\) to be a unit at \(p\).

\subsection{Changing the fast half-trace}
Let \(L_0\) be the product of the raw moduli, including
\(B\) and all powers mentioned above. Put \(U=QL_0\)
and take
\[
 W=\ell_0 d\, L_0\!\!\prod_{\substack{q\mid(pr-1)(pr-s-1)\\
                              q\nmid 2prs}}q .
\]
Use \eqref{eq:linked55} with this \(W\), and
choose a fixed even \(b\ge321\) divisible by \(\varphi(Q)\).
Choose \(c>1\) congruent to \(1+p\bmod p^2\) and
\(1\bmod\ell_0\). Put \(j_0=\varphi(p^2\ell_0)\) and
\begin{equation}\label{eq:localtrace55}
\begin{aligned}
  T_* &= T_0+U^{j_0}(c-T_0)
         +p^2\ell_0 U^{2j_0}(1+T_0^2),\\
  T   &= 1+(NM)^b(T_*-1).
\end{aligned}
\end{equation}
Impose the equation \(J_f^2=1+(T^2-1)X^2\), the two
tests~\eqref{eq:tests55}, and the previous tests with
\(\ell_0\mid J_f-1\) replacing \(3\mid J_f-1\).
These are initially interpreted over \(R_p\).
In particular we keep the factor \(1/p\) in \(M\).

On integral slow data and residual with \(N,M\) positive
integers, \(T_*>1\) by the positive quadratic term and
\(U^{j_0}\ge1\). Since \(U\) is prime to \(p\ell_0\),
we have \(T_*\equiv c\bmod p^2\ell_0\).
The congruences \(N,M\equiv1\bmod W\) hold in \(\Z\)
as \(p\nmid W\). Both integers are odd. Thus
\[
 T>1,\quad T\equiv T_0\bmod U,\quad
 T\equiv1\bmod\ell_0,\qquad T\equiv1\bmod (NM)^b .
\]
Indeed \((NM)^b\equiv1\bmod Q\), and \(L_0\mid W\).
We also have
\[
 v_p(T^2-1)=1+bv_p(NM),
\]
which is odd even when \(p\mid M\). Lemma~\ref{lem:localpell55}
now gives a signed index. The test modulo \(\ell_0\)
selects \(+T_n(T)\), since \(T_n(1)=1\). Replacing \(T\)
by \(T_0\) at the same index preserves every test modulo
the raw moduli, their stripped divisors, and \(Q\).
The original orientation at three holds automatically for
\(T_n(T_0)\), including when \(p=3\).

\subsection{A terminal equation over the localisation}
Write all tests as fractions \(f_i\) required to belong
to \(R_p\). They consist of the old numerators divided by
their actual moduli, with the orientation change, and
\(\mathcal C_N(X)/N^b,(X^2+s)/M\). Let \(l\) be their count.
Let \(b_0\) be the product of the distinct fixed exceptional primes
of~\cite[Lemma 9.1]{SX}, enlarged to include \(2,3,\ell_0,s,r\).
Put
\[
                    \tau=\sum_{i=1}^l b_0^{i-1} f_i^l .
\]
On a rational branch with \(h,E,v,X\in R_p\), the preceding
local calculation gives \(T\in R_p\), hence \(J_f\in R_p\)
by its square. Since \(N,M\) can share only \(s\) as a prime and
are prime to every previous modulus in \(R_p\), \(\tau\in R_p\)
forces both new tests. At a prime outside the exceptional
set dividing a new modulus, only that fraction can have a
pole. At an exceptional prime the valuations of the
nonzero summands are distinct modulo \(l\).
This argument for the two new tests precedes all uses of
integer decoding.

By Proposition~\ref{prop:reverse55} the slow parameters,
residual and coefficient \(v\) are now integral and
\(\alpha\ge0\). Lemma~\ref{lem:localpell55} then gives
\(X,J_f\in\Z\). All old denominators are prime to \(p\)
after replacing the orientation. The integer support
separation of~\cite[Lemmas 9.4, 9.5]{SX} applies at this
point. The same valuation argument now forces every old
test over \(\Z\), since outside the fixed exceptional set
different old moduli are coprime. In particular a possible
factor \(p\) of \(M\) cannot erase any old test.

To recover the rational branch, choose a nonvanishing
integer polynomial \(F(e)>0\) clearing the coefficients of
\(T\) in the parameters and \(Y\), using a sufficiently
large power of the original trace clearing and of \(p\).
Set \(J'=FJ_f\) and use the second monic equation
\[
           (J')^2=F^2+((FT)^2-F^2)X^2 .
\]
Over the polynomial ring in \(z=(e,h,E,v,X)\) take the
free algebra of rank four given by the two monic equations.
Write \(\tau=\Omega/\Pi\) using integral polynomial
representatives, clearing constant and input denominators
in both numerator and denominator. For \(z\in R_p^5\) with
\(e\in\mathbb N\), the denominator is nonzero on every
complex branch. To see this, embed its algebraic values in
\(\overline{\Q}_2\). The slow root is integral there. Since
\(A\) is odd and \(u\) is integral there, \(Y^2\equiv1\)
modulo the maximal ideal and \(Z^C\) reduces to one in
the formal quadratic coefficient algebra. Indeed in the
residue field \(\omega^2=0\) in this algebra, and squaring
eliminates its linear term. Thus each parent reduces to
\(1+\omega\), each required odd ordinate and even half-trace
to one. The raw moduli, and also \(\Theta,\Psi,N,M\),
are units there. The seeds and input clearings are nonzero.

Define
\[
 g=\sum_{i=0}^4p^i z_i^{10},\qquad
 L=((1+p)(1+pg^2))^k,\qquad
 \mathcal A=\Pi(t-L^2Y-LJ')-\Omega .
\]
Use the determinant of multiplication by \(\mathcal A\)
in this algebra as the equation in five unknowns for the
chart. After specialisation it vanishes precisely when
\[
                   t=L^2Y+LJ'+\tau
\]
holds at a complex branch. Indeed a nonunit of the finite
complex algebra belongs to a maximal ideal, and the
denominator is nonzero on every branch. This reasoning
allows repeated roots.

We give the separation estimate since an archimedean
bound alone would leave a gap for unbounded denominators.
Put \(H_\infty=\max(2,\|z\|_\infty)\),
\(H_p=\max(1,\|z\|_p)\) using maximum norms, and
\(H_*=H_\infty H_p\). Then \(|L|_\nu\ge H_\nu^k\)
at both places. At infinity this follows by positivity.
If \(H_p=p^m>1\), the nonzero terms of \(g\) have distinct
valuations modulo ten, and \(v_p(g)\le4-10m\).
For \(H_p=1\) the base of \(L\) is a unit at \(p\).

For an effective \(c_1\) independent of \(k,t,z\), every
conjugate of \(Y,J',\tau\) is bounded at these places by
\(H_*^{c_1}\). Apply the root bound successively to the
monic equations. For the inverse denominator use the
determinant of multiplication by \(\Pi\). This is a
nonzero element of \(R_p\), so the product of its two
absolute values is at least one. Upper bounds at the two
places therefore give inverse bounds. The adjugate matrix
now bounds \(\Pi^{-1}\) and hence \(\tau\).
All exponents can be obtained from the fixed degrees and
coefficient sums, absorbing constants since \(H_*\ge2\).

Suppose \(t\in R_p\) and subtract its equation from any
conjugate equation. After division by \(L\), we have
\(|L(Y-Y^\sigma)|_\nu\le H_*^{c_1+2}\)
under every embedding at these two places. Outside \(p\)
all the roots are integral at finite places by monicity.
The product formula, normalised by the degree of a common
number field, would give
\(1\le H_*^{2(c_1+2)-k}\) if \(Y\ne Y^\sigma\).
Choose \(k>2(c_1+2)\). This proves rationality of \(Y\).
Subtracting again without division gives the same bound
for \(L(J'-(J')^\sigma)\), hence \(J'\) is rational too.
Monicity gives \(Y,J'\in R_p\) and the equation for \(t\)
gives \(\tau\in R_p\), as required.

\begin{proof}[Proof of Theorem~\ref{th:five55}]
An \(R_p\)-zero yields a rational branch passing the
linked tests, then integral data with the correct sign,
and finally a signed fast index passing all the original
tests at \(T_0\). The reverse implication of the mixed
construction gives \(e\in D\).

Conversely take the fixed true data and the class
\(n_0\bmod P\) supplied by that construction. Apply
Proposition~\ref{prop:forward55} with those data.
Choose a positive \(n\equiv n_0\bmod P\) lying also in
the class modulo \(N^bM\) supplied for \(X\).
This is possible since \(\gcd(NM,P)=1\).
Set \(X=D_n(T)\), \(J_f=T_n(T)\). The congruence
\(T\equiv1\bmod N^bM\) gives \(X\equiv n\bmod N^bM\)
and hence the two new tests.
Since \(T\equiv T_0\bmod U\), every old test involving
the raw or stripped supports holds, as does the test
modulo \(Q\). The orientation follows from
\(T\equiv1\bmod\ell_0\). All fractions are integral over
\(\Z\), so \(t=L^2Y+LJ'+\tau\) is an integer.
The polynomial is the product of the determinants over
the finite list of charts. Finally choose \(D\) undecidable.
\end{proof}

The forward proof actually gives infinitely many different
integers \(v\) for every successful input, and infinitely
many \(X\) for each such \(v\). It does not eliminate \(v\).
The conclusion concerns one fixed prime at a time. In
particular it does not assert a result over \(\Q\).

\section{Integral witnesses at an odd inverted prime}\label{sec:odd56}

The argument for Theorem~\ref{th:five55} recovers
\(h,E,v,X\) as ordinary integers. The fraction \((X^2+s)/M\)
may still have a denominator at \(p\). To recover the terminal
coordinate as well, we will force \(N\equiv1\bmod p^2\)
once \(N\) is known to be an integer prime to \(p\).
The relation \(N=1+pr(M-1)\) then gives \(M\equiv1\bmod p\).

Retain the notation and hypotheses of
Sections~\ref{sec:gate55} and~\ref{sec:five55}.
For \((a_1,\ldots,a_6)=(-s,-1,d,p,\Theta,\Psi)\), replace
\(\mathcal C_N(X)\) in the first test of \eqref{eq:tests55} by
\begin{equation}\label{eq:odd56}
 \mathcal E_N(X)=
 \prod_{\rho}\ \prod_{\epsilon\in\{-1,1\}^6}
 \left(X-\rho-\sum_{i=1}^6\epsilon_iN^i\sqrt{a_i}\right),
\end{equation}
where \(\rho\) runs over the primitive \(p^2\)-th roots of
unity. The inner product is a polynomial with integer
coefficients in \(X-\rho,N,a_1,\ldots,a_6\) by independent
sign symmetry. Taking the resultant with \(\Phi_{p^2}\)
gives an integer polynomial in the parameters.
The original exponent \(b\) suffices.

\begin{lemma}\label{lem:oddreverse56}
If \(N^b\mid\mathcal E_N(X)\) in \(R_p\), each prime \(q\)
of \(N\) is one modulo \(p^2\) and each \(a_i\) is a nonzero
square modulo \(q\). Conversely, if \(N\) is a positive
integer prime to \(p\) satisfying these local conditions,
the divisibility holds on an integer residue class modulo
\(N^b\).
\end{lemma}
\begin{proof}
Let \(u=v_q(N)>0\), where \(q\ne p\) is odd. The roots
\(\rho\) reduce to distinct elements of exact order \(p^2\),
since \(q\nmid p^2\). Only one of them can reduce to \(X\).
Without such a root the whole product is a unit, since
every \(a_i\) is integral at \(q\). If such a root exists,
then \(q\equiv1\bmod p^2\) and the root belongs to \(\Q_q\).
Only the \(64\) factors at this root can contribute.
For \(q=s\), the first radical term has valuation \(u+1/2\),
the later ones have valuation at least \(2u\), and \(X-\rho\)
has integral valuation or is zero. Thus the valuation of
the product is at most \(64(u+1/2)<bu\).

For \(q\ne s\) all six radicands are units, as in the proof
of Proposition~\ref{prop:reverse55}. If \(a_i\) is the
first nonsquare residue, the Frobenius argument of
Lemma~\ref{lem:packed55} bounds each of the \(64\) valuations
by \(iu\). Pair the factors differing only in the sign of
the first radical. Their difference has valuation \(u\),
so at most one member of each pair can have valuation
greater than \(u\). The sum is at most \(32(1+6)u<bu\).
This proves necessity. For the converse lift one primitive
root of unity and the six square roots at each prime by
Hensel's lemma. Choose \(X\) congruent to the resulting sum
modulo \(q^{bu}\), and combine the classes by the Chinese
remainder theorem.
\end{proof}

\begin{lemma}\label{lem:oddforward56}
Proposition~\ref{prop:forward55} holds with the first
numerator replaced by \(\mathcal E_N(X)\) and with the
additional condition \(M\equiv1\bmod4sp\).
\end{lemma}
\begin{proof}
Take the same class \(\ell\bmod m\) constructed there.
In particular
\[
  \gcd(m,2spr)=\gcd(m,\ell(\ell+pr-1))=1 .
\]
The extra congruence on \(M\) involves a prime of the
multiplier \(pr\), so it cannot simply be added to this
modulus in \cite[Theorem 1.1]{FHRSS55}. Instead use their
sieve estimate for a fixed pair of admissible parameters,
before passing from a genus to a single form.

In the notation of \cite[Sections 2 and 3.3--3.5]{FHRSS55}
take the form, discriminant, shift and multiplier to be
\[
 f(x,y)=x^2+4sp^2y^2,\qquad D_f=-16sp^2,\qquad
 A_f=1-pr,\qquad B_f=pr .
\]
The form is primitive positive definite with leading coefficient
one and nonsquare discriminant. The shift is nonzero, even
and coprime to the multiplier. We have
\(\gcd(m,2D_fB_f)=\gcd(m,\ell(\ell-A_f))=1\).
Use their pair \(d_f=L_f=1\), distinct in notation from our
fixed prime \(d\). All valuations of \(d_f\) are zero.
At \(s,p\) the discriminant valuations are \(1,2\),
respectively. In both cases row (1) of their Table 1 gives
the prime itself as local modulus and admits \(1\), since
the leading coefficient and the part of \(d_f\) away from
the prime are both one. This includes \(p=3\).
At two the discriminant valuation is four, so row (10)
of Table 2 gives modulus four and class one. Their
equation (2.3) thus gives \(Q_f=4sp\). In particular
\(0<L_f<Q_f\), \(d_f\) is squarefree,
\(2\mid A_fB_fd_f\), and \(B_fd_fL_f+A_f=1\).

Fix their sieve parameter \(Z>3\). For sufficiently large
counting bound \(Y_0\), the condition
\[
  |Q_f B_f d_f D_f\Pi_{Z,D_f,A_f}m|<(\log Y_0)^{15}
\]
holds since every factor on the left is fixed.
The constant \(C_0\) in \cite[Section 3.5]{FHRSS55}
is positive here. Its factors outside a finite set have
logarithms of the form \(\chi(q)/(2q)+O(q^{-2})\) at primes
\(q\), and the series of the linear terms converges by
Mertens' theorem in arithmetic progressions since \(\chi\)
is nonprincipal. All the finite factors are positive.
By \cite[Lemma 3.6]{FHRSS55}, the number of sifted elements
with all prime factors in their set \(\mathcal P\) tends
to infinity. Indeed the main term in their lower bound has
order \(Y_0/(\log Y_0)^{3/2}\) for fixed parameters and the
error is \(O(Y_0/(\log Y_0)^{20})\). By the definitions
of their sets in Section 3.3, each such element has the form
\[
 M=\frac{N-A_f}{B_fd_f},\qquad
 N\equiv B_fd_fL_f+A_f\pmod{Q_fB_fd_f},\qquad
 N\equiv\ell\bmod m
\]
with \(N>|A_f|\) prime and with the additional sieve
coprimalities. In particular \(M>0\), \(M\equiv1\bmod4sp\),
and every prime \(q\mid M\) satisfies \((-s/q)=1\), since
the signed squarefree kernel of \(D_f\) is \(-s\).
The primes in this argument are supplied with the fixed
residue \(L_f=1\), so no inference about the distribution
among residue classes of primitively represented values is
necessary.
We need only these properties. They exclude \(p,r,s\)
from \(M\), using \(\chi(p)=\chi(r)=-1\).

Discarding finitely many primes \(N\), we have
\(\gcd(NM,pP)=1\) by the original choice of \(\ell\bmod m\)
and \(\gcd(N,M)=1\) since a common prime divides \(pr-1\).
The relation \(N=1+pr(M-1)\) gives \(N\equiv1\bmod p^2\)
and \(N\equiv1\bmod4pr\). Thus the formula for \(v\) and
the reciprocity argument in Proposition~\ref{prop:forward55}
give an integer \(v\) and all six square residues modulo
\(N\). Lemma~\ref{lem:oddreverse56} and a square root of
\(-s\) modulo \(M\) give the desired joint class.
\end{proof}

\begin{theorem}\label{th:odd56}\resultoddstrong\end{theorem}
\begin{proof}
Make the sole replacement \eqref{eq:odd56} in the fraction
list and recompute the effective separation exponent for
the resulting polynomial. The denominator and support
arguments of Section~\ref{sec:five55} are unchanged.
Lemma~\ref{lem:oddreverse56} supplies every local conclusion
used in the proof of Proposition~\ref{prop:reverse55}.
In particular \(h,E,v\) are integers, \(\alpha\ge0\), and
\(N,M\) are positive integers with \(p\nmid N\).
Every prime of \(N\) is one modulo \(p^2\), so
\(N\equiv1\bmod p^2\) and \(p\nmid M\).
The fast Pell argument recovers
\(X,J_f\in\Z\) and the original congruences. Therefore
\(e\in D\). All the test fractions are now integers, since
their numerators are integral, their denominators are prime
to \(p\), and they belong to \(R_p\). In particular
\(\tau\in\Z\), and the identity \(t=L^2Y+LJ'+\tau\) gives
\(t\in\Z\). Conversely Lemma~\ref{lem:oddforward56} supplies
the joint class modulo \(N^bM\), coprime to the old period.
The same choice of fast index and terminal value as in
Theorem~\ref{th:five55} gives an integral zero.
\end{proof}

\begin{example}\label{ex:odd56}
Use \(p=5,s=17,d=13,r=41,W=429\) as in
Example~\ref{ex:pfive55}, with \(h=E=\alpha=0\).
For \(v=850\) the two primes are
\[
 N=59802601,\qquad M=291721=1+2\cdot4spW .
\]
Here \(N=1+205(M-1)\) is one modulo \(25\).
The residue \(7167825\bmod N\) has order \(25\), as is
verified by raising it to the fifth and twenty-fifth powers.
For the first test with \(b=512\), the product has \(1280\)
factors and at most \(64\) can contribute at \(N\).
\end{example}

\section{Five variables over the dyadic rationals}\label{sec:sx56}

Write \(R_2=\Z[1/2]\). The proof of
Theorem~\ref{th:five55} uses the residue of an integer
modulo four to determine its sign. It also imposes a
congruence modulo a power of two on a Pell ordinate.
Neither operation survives in \(R_2\). We recover the sign
from the characters modulo three and five. For the second
condition we recover the index of the Pell point modulo a
power of two by reducing the point at an odd prime.

\subsection{Recovering the sign and the denominators}

Let \(W\) be a nonzero odd integer divisible by
\(3\cdot5\cdot7\cdot29\), with \(3^2\nmid W\) and
\(11\nmid W\). Put \(K=11W\). For \(h,E,v,\alpha\in R_2\)
define
\begin{equation}\label{eq:dyadic56}
\begin{aligned}
 G&=h^2+2E^2, &
 \Theta&=1+2K^2\alpha, &
 \Psi&=1+2K^2 G^2,\\
 F&=\Theta\Psi, &
 N&=-3+F(4+Kv), &
 M&=(N+87)/88.
\end{aligned}
\end{equation}
For the moment all divisibilities are in \(R_2\). We have
\(F\equiv N\equiv1\bmod K\) and \(M\equiv1\bmod W\).
In particular all these elements are nonzero. Any common
odd prime of \(M,N\) divides \(87=3\cdot29\), and both
these primes divide \(W\). Also \(N\equiv-3\bmod F\) and
\(3\nmid F\). Define
\[
       (a_1,a_2,a_3,a_4)=(5,-3,\Theta,\Psi).
\]
These entries are units at each odd prime divisor of \(N\).
We strengthen the test of Section~\ref{sec:gate55} by
including a primitive sixteenth root of unity. The extra
factor of two in the order will make \(M\) odd in the
reverse implication, so that even the terminal coordinate
must be an integer. Put
\[
 \mathcal D_N(X)=
 \prod_{\rho^8=-1}\ \prod_{\epsilon\in\{-1,1\}^4}
 \left(X-\rho-\sum_{i=1}^4\epsilon_i N^i\sqrt{a_i}\right).
\]
The inner product has integer polynomial coefficients in
\(X-\rho,N,a_1,\ldots,a_4\) by independent sign symmetry.
The outer product is the resultant with the monic
polynomial \(\rho^8+1\), so \(\mathcal D_N\) also has
integer polynomial coefficients in its parameters.
Fix \(b=514\). Consider the conditions
\begin{equation}\label{eq:test56}
             N^b\mid\mathcal D_N(X),\qquad M\mid X^2+3 .
\end{equation}

\begin{lemma}\label{lem:cyclotest56}
If the first condition in \eqref{eq:test56} holds for
\(X\in R_2\), every odd prime \(q\) of \(N\) satisfies
\(q\equiv1\bmod16\), and each \(a_i\) is a square modulo \(q\).
Conversely, if these local conditions hold and \(N\) is a
positive odd integer, the first test holds on an integer
residue class modulo \(N^b\).
\end{lemma}
\begin{proof}
All roots appearing in the product are in an unramified
extension of \(\Q_q\). Indeed the polynomials defining them
have separable reductions, with nonzero constant terms.
If \(q\not\equiv1\bmod16\), then Frobenius changes the
residue of every \(\rho\), since each has exact order
sixteen after reduction. In this case no factor can have
positive valuation. Otherwise Frobenius fixes \(\rho\).
If \(a_i\) is the first nonsquare residue, it changes
the sign of the corresponding square root. As in
Lemma~\ref{lem:packed55}, the difference of each factor
from its conjugate has valuation \(i v_q(N)\). Thus the
valuation of each factor is at most \(4v_q(N)\). Even all
\(128\) factors together contribute at most \(512v_q(N)\),
which is insufficient. Conversely, lift a primitive
sixteenth root of unity and each of the four square roots
at every \(q\mid N\) by Hensel's lemma. Taking one sum at
each prime to precision \(q^{bv_q(N)}\) and using the
Chinese remainder theorem gives the desired class.
\end{proof}

\begin{proposition}\label{prop:reverse56}
Assume that \(\alpha\) is integral whenever \(h,E\)
are integral. If \eqref{eq:test56} holds for \(X\in R_2\),
then \(h,E,v\in\Z\), \(\alpha\ge0\), and \(N,M\) are
positive odd integers with \(N\equiv1\bmod16\).
\end{proposition}
\begin{proof}
Write \(N=\epsilon 2^k N_0\), with \(\epsilon\in\{1,-1\}\),
\(k\in\Z\) and \(N_0\) a positive odd integer.
By Lemma~\ref{lem:cyclotest56} every prime of \(N_0\) is one
modulo sixteen. In particular \(-1,2\) are squares at
these primes and \(N_0\equiv1\bmod16\). The tests
for \(5,-3\) and quadratic reciprocity give
\[
      (N_0/5)=(5/N_0)=1,\qquad
      (N_0/3)=(-3/N_0)=1 ,
\]
where the symbols are Jacobi symbols. Since \(N\equiv1\bmod5\)
and \((-1/5)=1\), \((2/5)=-1\), we obtain \(2\mid k\).
Since \(N\equiv1\bmod3\), it follows that \(\epsilon=1\).
In particular \(M>0\).

For \(D=\Theta,\Psi\), write \(D=\sigma 2^j D_0\) in the
same way. The square conditions for \(D,-1,2\) give \((D_0/N_0)=1\).
Since \(N_0\equiv1\bmod4\), reciprocity gives
\((N_0/D_0)=1\). But \(2^k N_0\equiv-3\bmod D_0\) and
\(k\) is even. Thus
\[
            (D_0/3)=(-3/D_0)=1 .
\]
This includes \(D_0=1\). Comparing \(D\equiv1\bmod3\)
with \(D_0\equiv1\bmod3\) gives \(\sigma=(-1)^j\).
In particular \(v_2(\Psi)\) is even, as \(\Psi>0\).
If \(h\) or \(E\) has a pole at two then \(v_2(G)<0\),
since the nonzero summands have different valuation parities.
This gives the contradiction
\[
                  v_2(\Psi)=1+2v_2(G)<0
                  \quad\text{and odd}.
\]
Consequently \(h,E,\alpha\) are integers. The integer
\(\Theta\) is odd, so its sign is positive. This forces
\(\alpha\ge0\).

Write \(M=2^a M_0\) with \(M_0\) positive and odd.
Every prime of \(M_0\) is one modulo three by the second
test and \(M\equiv1\bmod3\). Hence \(a\) is even. If
\(k\ne0\), the formula for \(M\) gives
\[
                     a=\min(k,0)-3 ,
\]
which is odd. Therefore \(k=0\), and \(N=N_0\equiv1\bmod16\).
Now \(N+87\equiv8\bmod16\), so \(M\) is an odd integer.
Finally \(KF\) is an odd integer. Equation~\eqref{eq:dyadic56}
implies that \(v\) is integral at two, giving \(v\in\Z\).
\end{proof}

\begin{proposition}\label{prop:forward56}
For \(h,E,\alpha\in\Z\) with \(\alpha\ge0\) and for every
positive integer \(P\), infinitely many integers \(v\)
give a prime \(N\), an odd positive integer \(M\), and
\(\gcd(NM,P)=1\). For these choices the two tests
\eqref{eq:test56} hold over \(\Z\) on a residue class of
\(X\) modulo \(N^bM\).
\end{proposition}
\begin{proof}
The numbers \(\Theta,\Psi\) are positive odd integers and
\(F\equiv1\bmod K\). Prescribe
\[
         N\equiv1\pmod{|W|/3},\qquad N\equiv-3\bmod F .
\]
Both moduli are prime to \(2\cdot3\cdot11\)
and are coprime to each other. The prescribed values make
\(N\) and \(N+87\) units at both moduli. For the second
modulus this uses \(87-3=84\) and \(3\cdot7\mid K\).
At each remaining odd prime of \(P\) other than \(3,11\)
avoid the two residues \(0,-87\). Combine all these
requirements into a class \(l\bmod m\).

Apply Fuchs, Hsu, Rickards, Schindler and Stange
\cite[Theorem 1.1(2)]{FHRSS55} with the form
\(x^2+xy+y^2\), multiplier \(88\) and shift \(-87\).
The form is primitive and positive definite with
discriminant \(-3\) and leading coefficient one.
The multiplier is even and coprime to the shift, and
\(\gcd(m,2\cdot3\cdot88)=\gcd(m,l(l+87))=1\).
We obtain infinitely many primes \(N>11\) in the
specified class with
\[
              N=88(x^2+xy+y^2)-87,\qquad \gcd(x,y)=1 .
\]
By primitivity \(M=x^2+xy+y^2\) is odd. Also
\(N\equiv M\equiv(x-y)^2\bmod3\), so both are one
modulo three. At any odd prime dividing \(M\), \(y\)
is a unit and \((2x+y)^2\equiv-3y^2\) modulo that prime.
Thus these primes are one modulo three, excluding \(11\).
We have \(\gcd(NM,P)=1\) and \(N\equiv1\bmod16\) since \(M\) is odd.
Moreover \(N\equiv1\bmod11\), and hence \(N\equiv1\bmod K\).
It follows that
\[
                      v=\frac{N+3-4F}{KF}\in\Z .
\]
The numbers \(5,-3\) are squares modulo \(N\)
by reciprocity. For \(D=\Theta,\Psi\) we have
\((D/N)=(N/D)=(-3/D)=(D/3)=1\). Now use the converse of
Lemma~\ref{lem:cyclotest56} and lift the square roots of
\(-3\) at the primes dividing \(M\). The two classes combine
because \(N,M\) are coprime.
\end{proof}

\begin{example}\label{ex:moduli56}
Let \(h=E=\alpha=0\), \(W=3\cdot5\cdot7\cdot17\cdot29
=51765\), and \(v=16\). Then \(F=1\) and
\[
 N=9110641,\qquad M=103531=314^2+314\cdot15+15^2 .
\]
The number \(N\) is prime and \(13847^2\equiv-3\bmod M\),
using \(13847\equiv(2\cdot314+15)/15\bmod M\).
The tests can therefore be imposed simultaneously with
any index class modulo \(8\cdot17\).
With the same data and \(v=56\), the prime \(31887241\)
is nine modulo sixteen. The quadratic tests on the four
radicands still pass at this prime. The cyclotomic test
excludes it and the corresponding even \(M\).
\begin{center}
\begin{minipage}{.94\linewidth}
\centering
\begin{tabular}{rrrrl}
\toprule
\(v\)&\(N\)&\(M\)&\(N\bmod16\)&Order sixteen modulo \(N\)\\
\midrule
16 & 9110641 & 103531 & 1 & \(8676611\)\\
56 & 31887241 & 362356 & 9 & No such element\\
\bottomrule
\end{tabular}
\captionsetup{hypcap=false}\captionof{figure}{The additional congruence separates
two primes with the same quadratic tests.}
\end{minipage}
\end{center}
\end{example}

\subsection{Reading a dyadic index at an odd prime}

\begin{lemma}\label{lem:dyadicpell56}
Let \(t>1\) be an integer. Suppose either \(t\) is even,
or \(t\equiv1\bmod8\) and \(v_2(t^2-1)\) is odd.
For any \(J,X\in R_2\) with \(J^2=1+(t^2-1)X^2\) there
is a signed integer \(n\) with
\(J=\pm T_n(t)\) and \(X=D_n(t)\).
\end{lemma}
\begin{proof}
For even \(t\), a pole of \(X\) would give
\((J/X)^2\equiv-1\bmod4\) in \(\Z_2\), which is impossible.
Thus \(X,J\in\Z\). In \(\Z[\sqrt{t^2-1}]\) the least
norm-one unit greater than one has ordinate one, since
\(t+\sqrt{t^2-1}\) has this ordinate and the positive
ordinate increases with the unit above one. The assertion
follows by taking powers.

In the other case put \(t^2-1=2^{2a}D\) with \(v_2(D)=1\).
A pole of \(2^aX\) would make the valuation of \(J^2\)
negative and odd. Hence \(2^aX,J\in\Z\). As in the proof of
Lemma~\ref{lem:localpell55}, take the least norm-one unit
\(u+w\sqrt D>1\) in \(\Z[\sqrt D]\) and write
\[
 t+2^a\sqrt D=(u+w\sqrt D)^m,\qquad
                 2^a=wD_m(u),\qquad m\ge1 .
\]
If \(m\) is odd, \(D_m(u)\) is odd and so equals one.
This implies \(m=1\) by the recurrence. If \(m=2j\), then
\(D_m(u)=2T_j(u)D_j(u)\), so \(T_j(u)>1\) is a power of
two. This would give \(t=2T_j(u)^2-1\equiv-1\bmod8\).
Thus \(m=1\) and the assertion follows as before.
\end{proof}

We use the mixed construction of Sun and Xie
\cite[Proposition 9.3]{SX} in precisely the form recalled in
Section~\ref{sec:five55}. In particular \(Q\ge8\) is the
prescribed power of two and \(\gamma=1+Q/2\). We retain
the two slow parameters \(h,E\), the slow root \(Y\),
the residual test \(B\mid XZ_0-E\), the sign expression
\(\alpha\), and the programmed half-trace \(T_0\) from
that section. We specify the changes to the slow base,
the moduli and the fast recurrence.

Choose a prime \(\ell>29\) with \(\ell\equiv1\bmod Q\),
and an element \(\zeta\in\F_\ell^\times\) of order \(Q\).
Put
\[
         a_\ell=(\zeta+\zeta^{-1})/2,\qquad
         d_\ell=(\zeta-\zeta^{-1})/2\ne0 .
\]
Choose \(j\ge2\) with \(2^{2j}\) divisible by \(Q\).
Require
\[
  A\equiv1+2^{2j}\bmod 2^{2j+1},\qquad
  A\equiv9\bmod18,\qquad 11\ell\mid A .
\]
Indeed one may choose \(A_{\rm seed}\) arbitrarily large
in these classes, then use the seed formula of
Section~\ref{sec:five55}, taking the fixed multiples in
\(B_0,M_{\rm base},K_{\rm base}\) also divisible by
\(2^{2j+1}\) at their respective choice steps. This merely
enlarges the required power of two in the multiples, keeping
\(Q\) and the other conditions of
\cite[Proposition 9.1]{SX} unchanged. Take \(8\mid C\),
as is allowed in \cite[Lemma 9.4]{SX}.

Suppose first that \(h,E\in R_2\) and \(Y\) is rational.
Since \(Y^2=1+(A^2-1)(Vh)^2\), we have \(Y\in R_2\).
Now \(v_2(A^2-1)=2j+1\), so Lemma~\ref{lem:dyadicpell56}
applies with \(t=A\). In particular \(Vh,Y\) are integers
and the slow unit is \(\pm\lambda^i\) for a signed integer
\(i\). All raw supports are therefore odd integers.
They are units at \(3,11,\ell\), since at each of these
primes \(\lambda^2=-1\) in the quadratic coefficient algebra.
The parent ordinates and the half-traces of even powers
are then \(\pm1\). Let \(L_0\) be the product of the raw
supports with the full powers used in Section~\ref{sec:five55}.
Set
\[
                     W=3\cdot5\cdot7\cdot29\cdot\ell L_0 .
\]
This satisfies every hypothesis of \eqref{eq:dyadic56}.
In particular the exponent of three in \(W\) is exactly one.

We still have \(T_0\in R_2\) before we know \(h,E\in\Z\).
Indeed in the quadratic coefficient algebra over \(R_2\)
we have \(Z=Y+\omega Vh\) and \(Z^C\equiv1\bmod V\).
Thus the whole-seed divisions and their inverses are valid
over \(R_2\) by the calculation in Section~\ref{sec:five55}.
The old test numerators are also in \(R_2\) for
\(X,J_f\in R_2\). Once \(h,E\) are integers we have the
original integral slow data, including integral \(\alpha\).

Choose a positive even integer \(c>1\) with
\(c\equiv1\bmod3\) and \(c\equiv a_\ell\bmod\ell\).
For \(j_0=\varphi(6\ell)\) set
\begin{equation}\label{eq:trace56}
\begin{aligned}
 T_*&=T_0+L_0^{j_0}(c-T_0)
                +6\ell L_0^{2j_0}(1+T_0^2),\\
 T&=1+(NM)^b(T_*-1).
\end{aligned}
\end{equation}
Use \(J_f^2=1+(T^2-1)X^2\) as the fast equation.
Keep the old tests at the raw and stripped supports and
the orientation \(3\mid J_f-1\). Replace \(Q\mid X-\gamma\)
by the following two tests. Choose arbitrary fixed integer
lifts of the residues on the right.
\begin{equation}\label{eq:index56}
     J_f\equiv T_\gamma(a_\ell)\bmod\ell,\qquad
     X\equiv D_\gamma(a_\ell)\bmod\ell .
\end{equation}
Include \eqref{eq:test56}.

To see why the index test works, suppose for now that
\(h,E,v\) are integers and \(N,M\) are positive odd integers
as in Proposition~\ref{prop:reverse56}.
Then \(T_*\) is even because \(L_0\) is odd, and the
positive quadratic term gives \(T_*>1\). The congruences
\(N,M\equiv1\bmod W\) now hold over \(\Z\). Thus \(T>1\) and
\[
   T\equiv T_0\bmod L_0,\qquad T\equiv1\bmod3,\qquad
   T\equiv a_\ell\bmod\ell,\qquad T\equiv1\bmod (NM)^b .
\]
Since \(NM\) is odd, \(T\) is even.
Lemma~\ref{lem:dyadicpell56} gives an index
\(n\) for every \(R_2\)-point on the fast equation.
The orientation at three gives \(J_f=T_n(T)\), since
\(T_n(1)=1\). As \(d_\ell^2=a_\ell^2-1\), we have
\[
              T_n(a_\ell)+d_\ell D_n(a_\ell)=\zeta^n .
\]
Consequently \eqref{eq:index56} implies \(n\equiv\gamma\bmod Q\).
Conversely this congruence determines both residues in
\eqref{eq:index56}, by using \(\zeta^n\) and \(\zeta^{-n}\).
At the old base \(T_0\) it is precisely the required condition
\(D_n(T_0)\equiv\gamma\bmod Q\), since \(T_0\equiv1\bmod Q\).
All old tests at the raw and stripped supports transfer
between \(T\) and \(T_0\) at the same signed index.

\subsection{One polynomial in five variables}

We spell out the order of the integrality arguments. It
is essential to recover \(h,E,v\) before invoking the
integral congruences of the mixed construction. Form the
list of fractions \(f_i\) from the tests above, with
\(\mathcal D_N(X)/N^b\) and \((X^2+3)/M\) as the two
new fractions. In \eqref{eq:index56} use the two
differences divided by \(\ell\). With \(l\) the number
of fractions put
\[
                  \tau=\sum_{i=1}^l b_0^{i-1} f_i^l ,
\]
where \(b_0\) is the product of the fixed exceptional primes
of \cite[Lemma 9.1]{SX}, enlarged by \(2,3,11,\ell\),
each prime occurring only once.

Suppose that \(h,E,v,X\in R_2\) and both Pell roots are
rational. By the slow calculation \(T_0\in R_2\).
Equations~\eqref{eq:dyadic56} and \eqref{eq:trace56}
give \(T\in R_2\), and hence \(J_f\in R_2\).
If \(\tau\in R_2\), the two new tests hold in this ring.
In fact, at each odd prime of \(N\) or \(M\), only one of
the fractions can have a pole, since neither modulus
meets the other or any old support, including \(3,\ell\).
At any exceptional odd prime the valuations of the nonzero
summands are distinct modulo \(l\), and a pole of a fraction
would give a summand of negative valuation. At an ordinary
odd prime a unique pole cannot cancel either.

Proposition~\ref{prop:reverse56} gives \(h,E,v\in\Z\)
and \(\alpha\ge0\). The fast Pell lemma now gives
\(X,J_f\in\Z\) with the possible choice of sign on \(J_f\).
By the separation of integral supports in
Section~\ref{sec:five55}, outside the exceptional set at
most one of the remaining fractions can have a pole.
Thus \(\tau\in R_2\) forces all the remaining tests in
\(R_2\). Their moduli are odd and their numerators integral,
so these tests hold in \(\Z\). In particular the two tests
at \(\ell\) and the orientation at three are recovered.
Both new moduli are also odd, so both new fractions
are integers as well. This proves \(\tau\in\Z\).

For the terminal determinant use the construction of
Section~\ref{sec:five55} with \(p=2\). Explicitly, choose
a positive integer polynomial clearing \(F_1(e)\) for
\(T\), absorbing the constant denominators in
\eqref{eq:dyadic56} and all powers of input denominators.
In particular \(F_1(e)\ne0\) at every input. The two
monic equations in the free algebra of rank four are
\[
 Y^2=1+\Delta(Vh)^2,\qquad
 (J')^2=F_1^2+\big((F_1T)^2-F_1^2\big)X^2 .
\]
Here \(J'=F_1J_f\). Write \(\tau=\Omega/\Pi\) with integral
polynomial representatives by clearing the displayed
denominators and the old seed and input denominators.

To check that \(\Pi\) is nonzero on every complex branch
at a dyadic tuple, reduce at a place above three.
The parameters and \(Y\) are integral at this place.
We have \(A\equiv0\bmod3\), and
\(Y^2\equiv1-(Vh)^2\bmod3\) in the residue field.
In particular the residue of \(Y\) lies in \(\F_9\).
The formal coefficient algebra for \(\omega^2=-1\)
over \(\F_9\) is a product of two copies of \(\F_9\).
In this algebra the two components of \(Z\) multiply to
one. Both have eighth power one, so \(Z^C\) reduces to
one. Each parent therefore reduces to \(\omega\), and
the required raw supports reduce to units. In particular
\(\alpha\) is integral at this place. The factors
\(\Theta,\Psi,N,M\) all reduce to one by
\eqref{eq:dyadic56}. As in Section~\ref{sec:five55},
all other denominator factors are nonzero input or
constant factors, which need not be units at three.
This proves the required nonvanishing without assuming
rationality of either root.

For \(z=(e,h,E,v,X)\), take
\[
      g=\sum_{i=0}^4 2^i z_i^{10},\qquad
      L=\big(3(1+2g^2)\big)^k .
\]
Take the determinant of multiplication by
\(\Pi(t-L^2Y-LJ')-\Omega\). The separation proof of
Section~\ref{sec:five55} uses only the two monic equations,
nonvanishing of \(\Pi\), and the estimates for \(L\).
At the finite place, if \(\max_i|z_i|_2=2^m>1\) then
the distinct valuations modulo ten give
\(v_2(g)\le4-10m\). Otherwise \(3(1+2g^2)\) is a unit
at two. The real estimate follows by positivity as before.
Thus the same effective choice of a sufficiently large
\(k\) forces \(Y,J'\) rational whenever the determinant
vanishes at \(t\in R_2\). The terminal identity
\(t=L^2Y+LJ'+\tau\) and monicity then give \(\tau\in R_2\).

\begin{theorem}\label{th:sx56}\resultdyadicfive\end{theorem}
\begin{proof}
Take the product of the determinants over the finite list
of charts. A dyadic zero gives a rational branch with
\(\tau\in R_2\), hence integral slow data, the sign
\(\alpha\ge0\), and a signed index passing all the tests
at \(T_0\). This implies \(e\in D\) by the mixed construction.
We have \(h,E,v,X\in\Z\), hence \(L,Y,J'\in\Z\).
Since \(\tau\in\Z\), the terminal identity also gives
\(t\in\Z\).

Conversely take a true chart and the fixed integral slow
data and residual of Section~\ref{sec:five55}. Its successful
index class \(n_0\bmod P\) may be refined so that \(Q\mid P\).
Then \(n_0\equiv\gamma\bmod Q\). Use
Proposition~\ref{prop:forward56} to choose \(v\) and an
index \(n\equiv n_0\bmod P\) lying in the required class
modulo \(N^bM\). This is possible since \(\gcd(NM,P)=1\).
Set \(J_f=T_n(T)\), \(X=D_n(T)\). Since
\(T\equiv1\bmod N^bM\), we have \(X\equiv n\bmod N^bM\)
and the two new tests hold in \(\Z\). All the others
hold by transport and \eqref{eq:index56}. Thus the
terminal identity gives an integer \(t\), as required.
\end{proof}

Together with Theorem~\ref{th:five55} this covers every
localisation of \(\Z\) obtained by inverting one prime.
The construction depends on the prime and retains the
fifth variable \(v\).

\clearpage
\section*{Reproducing the examples}
Run \path{python3 -B checks/check_gate55.py} and compare
\path{checks/gate55.json} apart from the interpreter
version. This checks the example, the packed congruence,
the choice of slow residues and finite Pell identities.
For the strengthened odd-prime and dyadic examples run
\path{checks/check_odd56.py} and \path{checks/check_sx56.py}
with Python 3 and compare against the accompanying JSON
files in the same way. These programs do not implement
the entire preprint construction.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}